\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,top=0.89in,bottom=0.90in,left=1.06in,right=1.06in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Entropy production from direction-erased spin-flip records},pdfauthor={Mark Gladden - Astra 6.2 Ultra},
 pdfsubject={Probability: interacting particle systems (MSC 60K35)},
 pdfkeywords={entropy production per site, spin-flip dynamics, direction-erased clips, local flux contraction, finite-sample estimation, cycle affinity}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\Tor}{\mathbb T}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\title{Entropy production from direction-erased spin-flip records}
\author{Mark Gladden - Astra 6.2 Ultra\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can a local record reveal entropy production when it cannot reveal which way time ran? We study stationary, translation-invariant spin-flip dynamics on finite binary tori, with a single channel per flip and bounded positive rates of known range. Static pattern frequencies and the small-lag coefficients of unordered pairs and flip-back triples determine the centered marginal-flux entropy production. Its deficit from the model path-space value per site is at most a constant times the boundary-to-volume ratio of a comparison box. Weighting the same observations gives an estimator that, at fixed dimension, range and rate ratio, uses polynomially many independent stationary clips for a prescribed additive error. Its computation can be exponential. A different instrument, retaining longer words up to whole-word reversal, recovers the population value exactly on a fixed patch through products of currents and cycle affinities. A synthetic nine-spin test separates these information bounds from practical accuracy. At two million three-frame clips per model, both point estimates lay within 0.10 of the truth, but neither established the prescribed 95 percent accuracy guarantee. A separate finite-lag certificate covers local rate products, not entropy production.
\end{abstract}

\section{What survives reversal?}
Imagine observing three sites on a nine-site ring. A clip shows the middle
spin flip and then flip back. Playing the clip backwards changes nothing.
Even in infinitely many clips of this kind, there is no indication of which
direction an individual transition took. Nevertheless the frequency of a
return records a \emph{product} of two rates. Combined with the sum of
the two stationary fluxes from an unordered pair, it determines the
magnitude of their imbalance. In our example the three-site readout is
$0.39612$, although the entropy production per site is $0.50582$.
The discrepancy persists with unlimited sampling and arbitrarily short
exposures: three sites already specify the rates but do not generally
specify the stationary flux ratio.

We examine three ways around this discrepancy. First, compare a centered
observation window with a smaller box in which total marginal inflow
equals total marginal outflow at every pattern. Individual edges need
not balance. This bounds the loss at the center by a surface-to-volume ratio
without any decay-of-correlation assumption (Theorem~\ref{thm:surface}).
Second, evaluate trial entropy-production bounds with weighted traffic
instead of estimating every window probability. A one-sided choice of trial
rates near the boundary provides a uniformly good candidate, even though
the correct rates and stationary law are unknown (Theorem~\ref{thm:stat}).
Third, if a clip can contain longer words of flips, one can pair an open
edge with a closed square in the \emph{same} clip. The resulting observable
measures a current times a cycle affinity including their relative sign
(Theorem~\ref{thm:loop}). The last two sections examine a more affordable
three-frame test and why it did not yield a calibrated estimate.

\paragraph{Relation to earlier work.}
The local rate-ratio expression for mean entropy production appears
explicitly in Maes and Redig \cite[Eq.~(3.10)]{MR}. The cluster
functional we reconstruct is that of Szab\'o, Tom\'e and Borsos
\cite[Sec.~IV, Eqs.~(7)--(8)]{STB}, who compared centered five- and
nine-site clusters. Neither the functional nor the idea of increasing its
window is new. Maes, Redig and Verschuere \cite{MRV} localized
fluctuation theorems in spin-flip and exclusion systems with boundary
corrections. Here the comparison controls a specific centered observable
and does not use an oriented trajectory action. Local time-asymmetry
estimators \cite{Ro}, estimators using time-symmetric events
\cite{meer}, and variational compression of many-body observations
\cite{AIK} motivate different measures or observation contracts. In
particular the forward and reversed laws of a record modulo reversal are
identical. Simply estimating their relative entropy would give zero.
We exploit the structure of the generator instead. None of the claims
below identifies dissipation through hidden parallel channels.

\section{Stationary edges and the loss at the boundary}
Let $\Tor=(\mathbb Z/L\mathbb Z)^d$ and $X_t\in\{0,1\}^{\Tor}$.
Write $\sigma^i$ for the configuration obtained by flipping bit $i$.
The generator and rate bounds are
\begin{equation}\label{eq:L}
 \mathcal L f(\sigma)=\sum_{i\in\Tor}c_i(\sigma)[f(\sigma^i)-f(\sigma)],
 \qquad 0<c\le c_i(\sigma)\le C<\infty .
\end{equation}
There is one channel per flip. A common translated table gives $c_i$ from
the bits in the sup-norm ball $B_R(i)$. The radius $R$ and bounds $c,C$
are known, the table need not be. Boxes used without periodic boundary
conditions embed in the torus. Strict positivity gives an irreducible
finite chain with a unique strictly positive stationary law $\pi$.
This law is translation invariant because the generator commutes with
translations. All observations start at stationarity. Spin labels are
time-even, meaning time reversal changes the order of the frames but does
not exchange the bit labels. Logarithms are natural.

Let $e$ denote relative entropy per site and unit time of the stationary
Markov path law relative to its time reverse. Put
$F_i(\sigma)=\pi(\sigma)c_i(\sigma)$. The log ratio of a path and its
reversal has endpoint term $\log\pi(X_0)-\log\pi(X_t)$ and a sum of log
forward/backward rate ratios at its jumps. Holding-time factors cancel,
and the endpoint term has stationary mean zero. Equivalently,
\begin{equation}\label{eq:ep}
 e=\sum_\sigma F_0(\sigma)\log\frac{F_0(\sigma)}{F_0(\sigma^0)}
   =\E_\pi\!\left[c_0(\sigma)\log\frac{c_0(\sigma)}{c_0(\sigma^0)}\right].
\end{equation}
Indeed the sum of density increments over all sites is
$-\E_\pi\mathcal L\log\pi=0$, with equal contributions by translation.
The first sum combines each unordered edge to give
$\mathcal J(f,r)=(f-r)\log(f/r)\ge0$. The second integrand need not
be nonnegative. In particular $0\le e\le C\log(C/c)$.

\subsection{The two moments of an unordered edge}
Fix a patch $W\supset B_R(0)$. For an edge $x,y=x^0$ of patch patterns
take $x_0=0$ as a \emph{label convention}. Set $u=\pi_W(x)$,
$v=\pi_W(y)$, $a=c_0(x)$, $b=c_0(y)$ and $Y_t=X_t|_W$. Define
\begin{align}
 T&=\lim_{h\downarrow0} h^{-1}\Prb(\{Y_0,Y_h\}=\{x,y\})=ua+vb, \notag\\
 P&=\lim_{h\downarrow0} h^{-2}\Prb((Y_0,Y_h,Y_{2h})=(x,y,x))=uab .
 \label{eq:two}
\end{align}
At fixed torus size, the semigroup on each leg is $I+h\mathcal L+O(h^2)$.
Every leg requires a change of the visible central bit. Its first-order
term must therefore be its central jump. For a return the first-order
terms on the two legs multiply, and both rates are fixed by the patch.
Summing over the initial exterior gives \eqref{eq:two}. Exterior jumps
are allowed by the full path law, not modeled by an effective patch
semigroup. Static frequencies and these two invariant moments determine
the \emph{unordered} roots $ua,vb$ from their sum $T$ and product $vP$.
Their contribution is
\[
 j_W(x)=\Delta\log\frac{T+\Delta}{T-\Delta},
 \qquad \Delta=\sqrt{T^2-4vP},\qquad
 d(W)=\sum_{x:x_0=0}j_W(x).
\]
It is zero at $\Delta=0$. Positivity keeps $T-\Delta>0$.
Figure~\ref{fig:window} shows the two observables and what their inversion recovers on a driven ring.
Refining any grouping increases $\sum\mathcal J(f,r)$: apply the
log-sum inequality once to $\sum f\log(f/r)$ and once with $f,r$
reversed. Thus $d(W)$ increases under inclusion and is at most $e$.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/01-local-window.pdf}
\caption{A three-site view determines the rates' context, not necessarily
the full flux imbalance. A: the grouped frames denote an unordered pair
and a palindrome for the example $x=000$, $y=010$; $u,v$ are their stationary
masses and $a,b$ the respective central flip rates. B: the four contractions
$d(W)$ on the driven nine-site ring of Section~\ref{sec:test} are computed
from stationary generator moments, not sampled clips. The dashed line marks
the full-ring production.}\label{fig:window}
\end{figure}

\begin{theorem}[Surface estimate]\label{thm:surface}
Let $\Lambda$ be a cube of side $\ell$, and let the centered window $W$
contain $B_R(0)$ with $i+W\supset\Lambda$ for every $i\in\Lambda$.
For example take a ball of radius $\max\{R,\ell-1\}$.
With $\partial_R\Lambda=\{i\in\Lambda:B_R(i)\not\subset\Lambda\}$,
\[
 0\le e-d(W)\le 2C\log(C/c)\,\frac{|\partial_R\Lambda|}{|\Lambda|}.
\]
\end{theorem}
\begin{proof}
For $x$ on $\Lambda$ put $\mu(x)=\pi_\Lambda(x)$ and
$k_i(x)=\E_\pi[c_i\mid X_\Lambda=x]$. Testing stationarity on an
indicator of each pattern gives
$\sum_i\mu(x)k_i(x)=\sum_i\mu(x^i)k_i(x^i)$, where $i$ ranges over
$\Lambda$. This identity for fluxes does not say that $X_\Lambda$ is a
Markov chain. Write $f_i(x)=\mu(x)k_i(x)$ and set
$D_\Lambda=\sum_{i,x}f_i(x)\log[f_i(x)/f_i(x^i)]$.
In this sum the terms involving $\log\mu$ cancel by the patternwise
inflow--outflow identity, so
\[
 D_\Lambda=\sum_{i\in\Lambda}\E_\mu
       \left[k_i(x)\log\frac{k_i(x)}{k_i(x^i)}\right].
\]
For $i$ in the interior this is exactly the site-$i$ contribution in the
second formula of \eqref{eq:ep}. On a boundary site both the true and
the conditional-rate expressions have absolute value at most $C\log(C/c)$.
It follows that $|D_\Lambda-|\Lambda|e|\le
2C\log(C/c)|\partial_R\Lambda|$. At site $i$, summing the fluxes on the
larger $i+W$ down to $\Lambda$ gives exactly $\mu(x)k_i(x)$ and the
reverse flux. The log-sum inequality therefore bounds the site-$i$ part of
$D_\Lambda$ by $d(W)$. Add the inequalities and use the preceding
upper bound $d(W)\le e$. The comparison is sitewise before averaging:
it does not require the return on a boundary edge of $\Lambda$ to
factor into the two conditional rates.
\end{proof}

The boundary fraction is at most $2dR/\ell$. For a fixed local table, the
inequality also passes to limits along locally convergent stationary tori:
the right-hand expression in \eqref{eq:ep} and fixed-window moments are
local. Fixed pattern masses stay positive by the forcing argument below.
Here the limiting $e$ means the limit of finite-torus densities, with no
identification asserted for arbitrary infinite-volume path measures.

\section{Polynomially many independent three-frame clips}
Learning a frequency for each large-window pattern would cost dearly in
samples. Instead we build a family of functions on those patterns before
reading any data. Each trial requires only a fixed number of averages over
the same records. In this section time is rescaled by $C$: rates belong to
$[\rho,1]$, where $\rho=c/C$, the lag is $s=Ch$, and we write
$e_*=e/C$. The symbol $r_i=c_i/C$ denotes the dimensionless actual rate.

\begin{theorem}[Three-frame sample bound]\label{thm:stat}
Fix $d,R$ and $0<\rho<1$. For $0<\varepsilon<1$, $0<\delta<1/2$,
there is a single rule, independent of the unknown table, with
$\Prb(|\widehat e_*-e_*|>\varepsilon)\le\delta$ for every model in the
class on a torus of the specified geometry. The sampling units are
independent stationary local clips, drawn without conditioning on a
flip or on a return. It
needs a comparison cube of side $O(1/\varepsilon)$ and its $R$-halo,
an interframe lag $s\asymp\varepsilon^{2+4d}$, and at most
\[
 O\!\left(\varepsilon^{-12-20d}
       [1+\log(1/\varepsilon)+\log(1/\delta)]\right)
\]
clips in each of a constant number of streams. Constants depend only
on $d,R,\rho$. The cube and halo must fit in the torus, or a smaller
known cubic torus can be treated in full with periodic trial rates. Each
clip supplies only a static frame, an unordered pair, or an identified
flip-back triple. Misses are recorded as zero contributions, not discarded.
The bounds do not include equilibration cost or guarantee fast computation.
\end{theorem}

\subsection{Trial forces with a one-sided boundary}
Let $n=|\Lambda|$ and $b=|\partial_R\Lambda|$. For any trial table of
rates in $[\rho,1]$, make an auxiliary $n$-spin chain with trial rates
in the interior and rate $1$ on every boundary site for both bit labels.
Denote its rates by $q_i$, its invariant law by $\nu$, and put
\begin{equation}\label{eq:forces}
 H_i(x)=\log\frac{\nu(x)q_i(x)}{\nu(x^i)q_i(x^i)},\qquad
 q_i^*(x)=q_i(x)e^{-H_i(x)} .
\end{equation}
Stationarity gives $\sum_i q_i^*(x)=\sum_i q_i(x)\le n$ pointwise.
Hence $e^{-H_i(x)}\le n/\rho$; applying the inequality at $x^i$ shows
$|H_i|\le\log(n/\rho)$. Only the auxiliary law is solved for.

In fact every family $H_i$ antisymmetric under the flip of its own bit
satisfies
\begin{equation}\label{eq:V}
 V(H):=\frac1n\sum_{i\in\Lambda}
       \E_\pi[r_i(H_i+1-e^{-H_i})]\le e_* .
\end{equation}
On each ordered full edge of dimensionless flux $f$ and reverse flux $r$,
the scalar inequality $f\log(f/r)\ge fH+f-r\exp H$ follows by optimizing
over $H$. Relabeling the last term on reversed edges gives
\eqref{eq:V}, because the full sitewise flux divergences all equal $e_*$.
The functions may ignore the exterior or use a larger observed halo.

Take a grid of mesh at most $\gamma$ in $[\rho,1]$, including its
endpoints. One trial rounds each true table entry \emph{up} to the nearest
grid point above it. For this trial write
$\kappa_i=\E[r_i\mid X_\Lambda]$. Then $q_i\ge\kappa_i$ everywhere,
including on the boundary where $\kappa_i$ need not be the entry of a
local table on $\Lambda$. The $\log\nu$ increments in $\sum_i\E[\kappa_i
H_i]$ cancel by actual marginal stationarity, not because $\mu=\nu$.
What remains is $\sum_i\E[\kappa_i\log(q_i/q_i^{\rm flip})]$.
Each interior term is within $2\gamma/\rho$ of $e_*$, by the mean value
bound for $\log$ and $\kappa_i\le1$. Each boundary term is zero. For
the other part of \eqref{eq:V}, use the pointwise identity
\begin{align*}
 \sum_i\kappa_i(1-q_i^*/q_i)
  &=\sum_i(\kappa_i-q_i)(1-q_i^*/q_i)\\
  &\ge-\sum_i(q_i-\kappa_i)\ge-b-n\gamma .
\end{align*}
The first equality is the auxiliary escape-rate balance. The one-sided
rounding is needed for the inequality: individual reversed rates need
not have a useful size-independent bound. Since $e_*\le\log(1/\rho)$,
this trial therefore satisfies
\begin{equation}\label{eq:good}
 V(H)\ge e_*-(1+\log(1/\rho))\,b/n-(1+2/\rho)\gamma .
\end{equation}

\subsection{Evaluating an antisymmetric test from symmetric data}
Select $i$ uniformly in $\Lambda$ independently of each realization.
All expectations in this subsection include this choice. Observe
$W=\Lambda+B_R(0)$, sufficient to evaluate every tested rate. A translation
can bring the chosen site to a fixed camera origin, shifting the comparison cube with it. Let $g$ be its
neighboring bit pattern on $B_R(i)\setminus\{i\}$, and let $a_g,b_g$
be the unknown dimensionless rates out of bits $0,1$. For a candidate
force take $z=H_i$ evaluated on the bit-zero representative of the pair.
The weights
\[
 w=z+\sinh z,\qquad v=1-\cosh z
\]
depend only on the unordered edge and selected site. On a static frame
set the active bit to zero to perform the same lookup. For clarity,
$\ind_g$ selects context $g$ and $\ind_0,\ind_1$ select the central bit.
Form the static averages $U_g=\E[\ind_g\ind_0 w]$ and
$V_g=\E[\ind_g\ind_1 w]$. Let $T_g$ be the unordered central-flip pair
coefficient on $W$ weighted by $\ind_g w$, and $T_v$ its version
weighted by $v$ without a context filter. The local pair formula gives
$T_g=a_gU_g+b_gV_g$ even for signed weights. For returns, sum over both starting bit labels and all other labels
having context $g$. The limiting coefficient is $\Prb(g)\,p_g$ with
$p_g=a_gb_g$. This works with a camera restricted to $B_R(i)$ or
with whole-window palindromes on $W$: on the leading two-jump path
only the selected bit changes. The finite-lag event probabilities
need not coincide. A static measurement supplies $\Prb(g)$.

\begin{lemma}[Reading the sign-optimized trial]\label{lem:read}
From these reversal-invariant statistics one can compute
\begin{equation}\label{eq:B}
 B(H)=T_v+\sum_g\sqrt{T_g^2-4p_g U_gV_g},
 \qquad V(H)\le B(H)\le e_* .
\end{equation}
\end{lemma}
\begin{proof}
For fluxes $f,r$ on the two labeled ends of an edge, the ordered terms in
\eqref{eq:V} combine into $(f+r)v+(f-r)w$. Flipping the sign of every
trial force in a chosen kinetic context changes the sign of $w$ there and
preserves $v$. The resulting field is antisymmetric since $g$ omits bit
$i$. Thus all such sign choices are admissible in \eqref{eq:V}. Grouping
by $g$ and maximizing over the independent choices replaces
$a_g U_g-b_g V_g$ by its absolute value. Its square is precisely the
discriminant in \eqref{eq:B}, regardless of the signs of $U_g,V_g$.
The identity choice gives the first inequality and \eqref{eq:V} gives the
second. The signs concern trial functions, not an inferred time direction.
\end{proof}

\subsection{Uniform control of finite cadence and sampling}
\begin{proof}[Proof of Theorem~\ref{thm:stat}]
Choose $\ell$ so the boundary term in \eqref{eq:good} is at most
$\varepsilon/4$, and $\gamma\le\varepsilon/[4(1+2/\rho)]$ of order
$\varepsilon$. The sizes $M=|W|$ and $n$ are $O(\varepsilon^{-d})$.
On a smaller known torus one may instead use the entire torus as the
comparison set, take all sites as interior under the periodic trial
table, and set $b=0$. Let
$K=2^{|B_R|-1}$ denote the number of neighbor contexts, or use the
corresponding quotient contexts if periodic sites coincide. At most
$G=(2+1/\gamma)^{2K}$ grid tables are needed on a uniform grid with
the final endpoint adjoined. Include the zero force. The maximum of the
population scores lies between $e_*-\varepsilon/2$ and $e_*$ by
\eqref{eq:good} and Lemma~\ref{lem:read}.

Divide $w$ and $v$ by $A=4n/\rho$. Their new absolute values are at most
one by \eqref{eq:forces}. This divides $T_v,T_g,U_g,V_g$ and the score
by $A$, leaving $p_g$ unchanged. The following bounds are uniform over
all templates.

\emph{Local denominators.} Introduce independent rate-one proposal clocks
at each site with independent uniform acceptance marks. A proposal is
accepted if its mark is at most the current dimensionless flip rate.
From any initial state, any specified pattern on $k$ sites can be arranged
at time one with probability at least $(\rho/\exp(1))^k$. Require no
proposals on already correct sites, exactly one with mark at most $\rho$
on each wrong site, and impose no other restrictions. By stationarity the
same bound holds for the pattern mass. For $p_g$ only
$k=|B_R|-1$ is needed. No division by a probability on the $n$-site
comparison cube occurs.

\emph{Finite lags.} For an unordered central-flip pair count divided by
$s$, exactly one central proposal and no others in $W$ produces
$e^{-Ms}$ times its limiting coefficient after thinning. The remaining
histories require at least two proposals in $W$ and have probability
$O(M^2s^2)$ for $s\le1/M$. Thus the bias for a weight bounded by one
is $O(M^2s)$. For a return both legs require at least one central
proposal. Exactly one in each leg and no other proposals in the window
gives $e^{-2Ms}$ times the limiting coefficient after division by $s^2$.
Among the other histories, a noncentral proposal costs $O(Ms)$ on top
of the $O(s^2)$ central events; or there are at least two central proposals
in one leg, with a proposal in the other, costing $O(s^3)$. The resulting
coefficient error is $O(Ms)$. Clocks outside the window cannot change
the relevant flip rates on the specified no-extra-proposal histories.

\emph{Propagation of error.} Clip the normalized scalar inputs to
$[-1,1]$ and $p_g$ to $[\rho^2,1]$, and replace negative empirical
discriminants by zero. If all inputs have error at most $\tau$, a
discriminant changes by at most $14\tau$ by telescoping its two products.
Thus \eqref{eq:B} changes in the original normalization by at most
$A(\tau+K\sqrt{14\tau})$, including at a zero discriminant. Estimating
the return numerator and context denominator to within a sufficiently
small fixed multiple of $\tau$ controls the ratio to $\tau$: if the
true denominator is at least $m_0=(\rho/\exp(1))^k$, the empirical
denominator may be floored at $m_0$ and the ratio error is at most the
sum of numerator and denominator errors divided by $m_0$, since $p_g\le1$.

Take $\tau$ a small constant times $(\varepsilon/(AK))^2$, and $s$ a
small constant times $\tau/M^2$ so the preceding bias uses at most half
the scalar error budget. A common dimensionless lag
$s\asymp\varepsilon^{2+4d}$ also suffices for smaller tori: use the
upper size bounds $A,M=O(\varepsilon^{-d})$ to set the same conservative
tolerance and lag. Static, pair,
and return sample contributions are bounded in magnitude by $1,s^{-1}$
and $s^{-2}$, respectively. Hoeffding's inequality and a union bound
over $O((G+1)(K+1))$ statistics give the remaining accuracy with failure
probability at most $\delta$ using
\[
 N=O\!\left(s^{-4}\tau^{-2}
             \log[(G+1)(K+1)/\delta]\right)
\]
independent clips per stream. Reusing a clip across functions is
legitimate in a union bound. Use dedicated streams or symmetric sampling
of adjacent pairs, not the putative first leg of a direction-erased movie.
On the single simultaneous event the empirical maximum differs
from the population maximum by at most $\varepsilon/2$. Adding its
one-sided population deficit gives the stated two-sided error.
Since one may take $\tau\asymp\varepsilon^{2+2d}$, the factor
$s^{-4}\tau^{-2}$ is of order $\varepsilon^{-12-20d}$. If $\rho=1$ all rates are
equal and $e=0$ identically.
\end{proof}

The auxiliary stationary system has $2^n$ states per trial. This dimension
does not appear in the concentration bound, but it explains why the
existence theorem is not a polynomial-time algorithm. Generating independent
stationary preparations is a separate cost. Adjacent clips from one slowly
relaxing system do not satisfy the stated sampling hypothesis. For an
absolute tolerance in physical units, apply the theorem at tolerance
divided by $C$ and multiply the estimate by $C$.

\section{A fixed window if longer words are visible}
Suppose now that the instrument distinguishes any bounded-length word of
patch configurations up to reversal of the \emph{entire} word. A word
is a sequence of frames spaced by the same lag. It is not an unordered
bag of transitions. This strictly changes the observation contract.

\begin{theorem}[Current times affinity on a fixed patch]\label{thm:loop}
Suppose $R\ge1$ and $B_{3R}(0)$ embeds in the torus. For
$0<\|j\|_\infty\le R$ put $S_j=B_R(0)\cup B_R(j)$ and let
$m_*=2\max_j|S_j|+5$. The limiting small-lag frequencies of words of at
most $m_*+1$ frames on $B_{3R}(0)$, modulo reversal, determine $e$
exactly. For fixed $d,R,\rho$, any $0<\varepsilon<1$ and
$0<\delta<1/2$, a dimensionless lag of order $\varepsilon$ and
$O(\varepsilon^{-2-2m_*}\log(2/\delta))$ independent stationary
clips per measurement family suffice to estimate $e/C$ within
$\varepsilon$ with probability $1-\delta$ or greater.
\end{theorem}

\subsection{Which circulations matter?}
Return to rates in physical time units. Put $A_g=\log(a_g/b_g)$ and
$J_g=\pi(g,0)a_g-\pi(g,1)b_g$ for the two rates and bit masses in a
central context. Equation~\eqref{eq:ep} reads $e=J^\top A$.
Form an integer matrix $D$ with columns $g$. Each row $p$ specifies
a neighbor $j$ as in the theorem and a root pattern on $S_j$ in which
the bits at $0,j$ are zero. Follow the four flips $0,j,0,j$ from the
root. Each step contributes $+1$ in the column of its translated
context for a $0$-to-$1$ flip and $-1$ for the opposite flip. If
$F_p,R_p$ are products of rates going around the square in its two
directions, then $\Phi_p=(DA)_p=\log(F_p/R_p)$.

If $Du=0$, the full edge field induced by a local vector $u$ has zero
circulation on \emph{every} configuration-space square. For a neighboring
pair of flips this follows by translating the listed roots, with a cyclic
shift or reversal of the loop. For non-neighbors, neither flip enters
the other's context, so opposite edges cancel. To see that the entire
field is a gradient, represent a closed walk by its sequence of flipped
site labels. Interchanging distinct adjacent labels preserves its line
integral by the square identity. Adjacent repeated labels cancel by
antisymmetry. Every label appears an even number of times, so sorting
and canceling gives zero circulation on the walk. A potential is now
defined by summing the field along any path from a fixed configuration.
Stationarity annihilates the expected generator increment of this
potential, and translation invariance identifies its pairing per site
as $J^\top u$. With $D^+$ the Moore--Penrose inverse, the difference
$A-D^+DA$ lies in $\ker D$, whence
\begin{equation}\label{eq:curl}
  e=J^\top D^+\Phi=\sum_{g,p}D^+_{gp}\,J_g\Phi_p .
\end{equation}
This is the usual cycle-force and gradient cancellation
\cite{Schnak,WVA} expressed on local types. The difficulty is that
measuring $|J_g|$ and $|\Phi_p|$ would leave their relative sign unknown.

\subsection{Two recorded words for one cross term}
Write $W=B_{3R}(0)$ and $\mu=\pi_W$. In a word $w=(x_0,\ldots,x_m)$
each leg changes exactly one specified bit between its sampled frames.
Use $M(w)$ for the $h^{-m}$ coefficient, i.e., the limit of the probability
of $w$ \emph{plus} that of its reverse divided by $h^m$. This double
counts a self-reversed word by convention, which is observable.
When all touched sites' neighborhoods are in $W$, the forward coefficient
is $\mu(x_0)$ times the product of the rates on all legs. To obtain it,
expand each required one-flip semigroup leg to first order. Rates on
this leading path do not depend on the initial exterior, and no exterior jump is needed. Uniformity in the total number of
sites will follow from counting proposals on $W$ alone, not from a
uniform full-generator expansion. The frames impose one jump per specified
leg in the leading term, so there is no factorial. Conforti and L\'{e}onard obtain a related closed-walk rate product
for a bridge in one short interval, with a factorial from the ordered
jump times \cite[arXiv version, Thm.~2.7(b)]{CL}. Here separate frames
assign a leg to each jump, and erasing the direction adds two products.

Fix a bit-zero pattern $x$, set $y=x^0$, and fix a square $p$. From
$x$ construct a stem $S$ flipping each disagreeing bit of $S_j$ in a
fixed order until the square root is reached. All other bits are held
fixed in the \emph{word definition}, not in the dynamics. Because
$S_j\subset B_{2R}(0)$, all stem and square rate neighborhoods lie in $W$.
Call the chosen square $Q$ and its reverse $\bar Q$. Form
\[
 w_+=S\,Q\,\bar S\,(x,y),\qquad
 w_-=S\,\bar Q\,\bar S\,(x,y).
\]
Here concatenation joins matching endpoints, and $\bar S$ unwinds the
entire stem before the final flip at the origin. Let $H_S$ be the product of the forward and reverse rate
on each edge of $S$ (empty product one). Each factor comes from a local
edge-return coefficient divided by its starting mass, using the
ordinary, not doubled, palindrome probability. With
$f_x=\mu(x)a_g$ and $r_x=\mu(y)b_g$, expanding both directions gives
\begin{align*}
 M(w_+)&=H_S(f_x F_p+r_xR_p),\\
 M(w_-)&=H_S(f_x R_p+r_xF_p).
\end{align*}
A reversal of only the square and a reversal of the entire word have
different effects. The undirected square word alone, divided by its
root mass, gives $L_p=F_p+R_p$. Its four edge-return products give
$P_p=F_pR_p$. Define
\[
 K(L,P)=\int_0^\infty\frac{dt}{t^2+Lt+P}.
\]
Partial fractions show $K(F+R,FR)=(\log F-\log R)/(F-R)$, with value
$1/F$ at equality. Subtracting the word coefficients and then summing
over all bit-zero initial patterns of context $g$ yields
\begin{equation}\label{eq:mixed}
 J_g\Phi_p
  = K(L_p,P_p)\sum_{\substack{x:\,x_0=0\\ g(x)=g}}
       \frac{M(w_+)-M(w_-)}{H_S}.
\end{equation}
The seven-leg example in Figure~\ref{fig:words} illustrates the contrast.
No sign alignment between clips is required. The formula also covers a
zero square affinity in a system with other nonzero affinities.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/02-word-contrast.pdf}
\caption{A square circulation is read relative to an edge in the same word.
A: two representative flip sequences on the seven-site patch of the driven
ring. On sites $0$ through $6$, both start with only bit $2$ set
(mask $4$); site $3$ is the center. Only the four square legs change order.
B: full-generator semigroup values of the difference of the two
reversal-class probabilities, divided by $h^7$, compared with its
limiting coefficient. The unscaled difference is tiny at $h=.001$; the
values are population calculations, not observed word frequencies.}\label{fig:words}
\end{figure}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:loop}]
The root and $x$ agree at the origin, so the stem uses at most $|S_j|-1$ flips. Thus \eqref{eq:curl} and
\eqref{eq:mixed} establish the population assertion within the stated
word length. For the statistical claim rescale the rates into $[\rho,1]$.
The patch and word list are fixed. Static divisors have a positive
lower bound from the forcing event, and stem products have lower bound
$\rho^{2|S_j|}$. For the square calibration
$2\rho^4\le L_p\le2$ and $\rho^8\le P_p\le1$.
The first derivatives of $K$ with respect to $L,P$ are bounded on this
rectangle: their integrands are bounded near zero and decay at least as
$t^{-3}$ at infinity. Thus the decoder is Lipschitz on its allowed input
ranges if denominators and intermediate products are clipped to their
a priori ranges. No division by $F_p-R_p$ is needed.

For a word of $m$ legs, exactly the designated proposal in each leg and
no other proposals in $W$ gives $e^{-m|W|s}s^m$ times the forward
coefficient. At least one designated proposal is necessary in every leg
of any compatible path. Requiring an extra one anywhere in these
fixed windows costs a further factor $O(s)$, by independent proposal clocks on disjoint time intervals. Indeed the
leg containing an extra proposal has probability $O(s^2)$ rather
than $O(s)$, and the other $m-1$ legs each require a proposal. The
normalized bias is $O(s)$ for each direction, uniformly in torus size. Hoeffding's inequality at lag proportional to
$\varepsilon$ now controls each word probability divided by $s^m$
to additive order $\varepsilon$ using the stated budget. The finite
list absorbs the union bound in the constants. Use shorter dedicated
records when needed. All constants here may grow rapidly with $d,R$.
If $R=0$ the independent-site chain is reversible without observation.
\end{proof}

Reversing cycles within a path has also been used to bound hidden-path
entropy production from the times between observed transitions
\cite{MSM}. Formula~\eqref{eq:mixed} instead compares two observable
classes of spontaneously occurring complete words on one patch. This
does not give fixed-radius exactness for the three-frame protocol.

\section{A nine-spin test with a fixed sampling budget}\label{sec:test}
We now compare the theoretical statements with finite-matrix and sampling
controls. Consider a nine-spin periodic line with nearest-neighbor rates.
Index the table by central bit plus twice the left bit plus four times
the right bit. Our driven example uses
\[
 (.16,\ 2.9,\ 1.9,\ .19,\ 2.6,\ 1.5,\ .22,\ .32).
\]
The second example uses $0.60\exp[-s_i(0.25+0.35(s_{i-1}+s_{i+1}))]$
for spins $s_i\in\{-1,1\}$. It is reversible with respect to the
density proportional to $\exp(0.25\sum_i s_i+0.35\sum_i s_i s_{i+1})$,
as follows by taking the ratio across a flip. The held-out test in
Section~\ref{sec:bank} supplies the estimator only the common rate bracket
$[0.15,3.0]$, not either generating table or stationary law. All numbers below concern model path-space entropy
production, in the original time units.

\subsection{Population and finite-lag controls}
Solving the 512-state stationary system gives $e=0.505817596$ on the
driven ring. Exact-generator calculations here and below refer to
floating-point evaluation of the finite model, not interval arithmetic.
For radii $1,2,3,4$, the four centered contractions from \eqref{eq:two}
are $0.396118796$, $0.489202089$, $0.501492142$, $0.505817596$.
The radius-one clip sees every kinetic neighbor yet misses about 22
percent of $e$. For the radius-one $000,010,000$
return in the driven example, the limiting coefficient is $0.07449657$.
Full semigroup projection gives $0.06886759$ at $h=.01$ and
$0.07431987$ at $h=.0003$ after division by $h^2$.

In this diagnostic only, use the driven table's range $[0.16,2.9]$ and
set the boundary flip rate of each open comparison box to $2.9$.
Using the true table in the interior, widths $3,5,7$ give limiting
scores \eqref{eq:B} of $0.09771346$, $0.25168315$, $0.32467635$.
A constant interior trial gives zero. At width five, replacing each
interior entry $t$ by $\min(2.9,\lceil 2t\rceil/2)$ gives $0.21761531$.
The full periodic true-table trial attains $e$. For the width-five diagnostic, the blind
score at semigroup means for $h=.01,.003,.001,.0003$ is respectively
$0.200217$, $0.236020$, $0.246439$, $0.250107$. At $h=.01$, twenty
multinomial replications per budget of this single trial gave score ranges
$[-.3531,.6051]$, $[-.0209,.3972]$, and $[.0956,.2330]$ for $10^5$,
$10^6$, and $10^7$ records per stream (four streams, ranges rounded
outwards). The seven-site snapshot and pair streams each allocate one
fifth of their records to each of the five box sites. The remaining
streams estimate the three-site return and its context mass. Products
were clipped to $[0.16^2,2.9^2]$ and negative discriminants to zero;
the final score was not floored.
These ranges are neither confidence intervals nor a test of the entire
grid. Finite-sample scores can exceed $e$.

For the longer-word instrument, the seven-site patch leaves two sites
hidden. Nearest-neighbor squares at displacement $+1$ give a $4$-by-$4$
local matrix of rank two. Contracting all mixed coefficients in
\eqref{eq:curl} gives $0.5058175955576527$ against a full directed
calculation of $0.5058175955576525$. This uses limiting coefficients
computed from microscopic fluxes, not empirical observations of every
word. A seven-leg contrast has limit $0.0023330840$ after division by
$h^7$. Direct masked semigroup propagation gives $0.0014726272$ at
$h=.01$, $0.0020284093$ at $.003$ and $0.0022263313$ at $.001$.
At the last lag, the \emph{raw probability difference} is only about
$2.23\times10^{-24}$. Exact recovery and feasible event rates are very
different requirements.

\subsection{A data-driven bank and its held-out result}\label{sec:bank}
The finite-budget test specified, for each model, a two-sided error
tolerance of $0.10$, confidence of at least 95 percent, at most two
million independent stationary three-frame clips, and at most 120 seconds
of offline estimator time. At each of the two fixed lags $h=.02,.04$,
500,000 clips were allocated to training and 500,000 to held-out
evaluation. The driven and reversible seeds were 8313003 and 8313013.
No additional trials or richer words were used for this test. The simulator draws multinomial counts of stationary middle frames.
Conditional on each middle frame it draws the two endpoints
independently from the backward and forward kernels. Grouping the
simulated records by middle frame changes their order, not the law of
their aggregate counts. The fitting and scoring procedures receive only
the middle snapshot, sorted unordered central-flip labels for the two
adjacent pairs on the relevant patch, and a three-site return label.
Thus they cannot use the orientation needed by the simulator.

For a context $g$ and a two-bit exterior assignment $z$ on five sites,
denote the static bit-0 and bit-1 masses by $u_z,v_z$.
Their population traffic relation is $t_z=u_z a_g+v_z b_g$.
The three-site return coefficient summed over the starting bit is
$P_g=m_g a_gb_g$ with $m_g=\sum_z(u_z+v_z)$. For each coefficient
use the fixed extrapolation $2A(h)-A(2h)$, where $A$ is the empirical
event frequency divided by the lag to power one for traffic and power
two for returns. For traffic each clip contributes the average of its two
adjacent unordered pairs. Static frequencies are pooled across lags.

Here are the details of the fitted bank. For each $g$ use the four
training traffic equations above in a bounded least-squares fit over
$[c,C]^2$. Divide each residual by $\sqrt{\max(|t_z|,.002)}$. A second
fit includes the product residual $m_g a_gb_g-P_g$, divided by
$\sqrt{\max(|P_g|,.002)/.02}$. Fit the latter from five starts: the
traffic solution, its swapped pair, $(.5,.5)$, $(c,C)$ and $(C,c)$.
Keep the solution of least residual among them. A global fit is not
assumed. Assemble the two fitted rate tables, their equal mixture, and
two $15$ percent shrinkages of the individual tables towards the constant
clipped total five-site traffic. For these five trials solve their
\emph{auxiliary} periodic 512-state stationary systems, and compute the
forces \eqref{eq:forces}. Include zero as a sixth candidate. On held-out
data, evaluate \eqref{eq:B} with nine-site traffic, static weights and
three-site rate products. Clip products to $[c^2,C^2]$ and replace
negative discriminants by zero before taking square roots. The maximum
is the frozen point estimator. Only the simulator and subsequent
diagnostics use the actual stationary law or true rates.

\begin{table}[htbp]\centering
\caption{Fixed-budget estimates and signed error decomposition per site.
The bank is fixed across score rows. The four shifts below the rule sum to estimate minus truth (up to rounding).}\label{tab:score}
\begin{tabular}{@{}lrr@{}}\toprule
 & Driven & Reversible\\ \midrule
True model entropy production              & $0.505817596$ & $0$\\
Best score at limiting moments             & $0.499698626$ & $0$\\
Best score at finite-lag mean moments      & $0.455753332$ & $0$\\
Held-out point estimate                    & $0.532286146$ & $0$\\ \midrule
Whole-ring window shift                     & $0$ & $0$\\
Witness shift (limiting score minus window value) & $-0.006118970$ & $0$\\
Finite-lag score shift                     & $-0.043945294$ & $0$\\
Sampling and maximization shift            & $+0.076532815$ & $0$\\
Estimate minus truth                       & $+0.026468551$ & $0$\\ \bottomrule
\end{tabular}
\end{table}

The traffic-only template won in each driven score row of
Table~\ref{tab:score}. On the control all five nonconstant-template
scores were negative and zero won. The middle score is the nonlinear
score \emph{at mean observations}, not the mean nonlinear score. In the
driven case the witness deficit and lag shift partly offset sampling
error. A post hoc check replaced the exact finite-lag moments by their
empirical values in each of the six orders of the three groups. The
average marginal shifts were $+.002372$ from snapshots, $+.010075$
from traffic, and $+.064086$ from returns. This is a decomposition of
one realization, conditional on one fitted bank. It estimates neither
sampling variance nor variation between training runs. No such replacement entered
the point estimator.

The traffic fit itself can be singular. In the driven case the ratios
of smaller to larger singular values of the four unweighted five-site
design matrices are $.0926,.1456,.1514,.1997$. For the reversible
example all four are below $3\times10^{-15}$. Its conditional bit odds
given the immediate neighbors do not vary with $z$, so the two design
columns are proportional. At detailed balance $u_z a_g=v_z b_g$,
and the gradient $(b_g,a_g)$ of the product constraint is proportional
to $(u_z,v_z)$ as well. Even a unique double root for exact data need not
have a regular first-order inverse for noisy data.

\paragraph{Why the test did not pass.}
In the archived single-thread run, generating the stationary law and
acquiring clips took $0.650$ seconds for the driven model and $0.409$ for
the reversible one. Fitting, scoring and diagnostics took $0.160$ and
$0.159$ seconds, respectively.
Estimator runtime was inside budget, but the prespecified two-sided
95 percent accuracy certificate was not obtained. In the driven case
only three short-lag returns were seen in one context, and a product
estimate clipped at the lower rate-product bound $c^2=0.0225$. The calibration-conditioned
simultaneous Hoeffding half-width before scaling, per unit signed
bounded weight, was below $0.005881$. Dividing return counts by $h^2$ magnifies
their errors. A raw score can lie above the true $e$, and an infinitesimal-lag
variational lower bound alone cannot supply the missing upper bound.

Even a priori lag control is costly. Uniformize the nine-spin generator
at total rate $\lambda=9C$. Conditional on $k$ proposals in a leg, the
chance of a central proposal is at most $k/9$. A traffic statistic
with weight bounded by $B$ vanishes unless the center is proposed.
Write $b_k$ for its conditional mean at count $k$. Within a
leg the embedded chain is independent of $h$, so $b_0=0$ and
$|b_k|\le Bk/9$. If $N$ has the Poisson law of mean $\lambda h$, then
\[
 h^{-1}\E b_N=C\,\E d_N,\qquad
 d_k=9b_{k+1}/(k+1),\quad |d_k|\le B .
\]
Its second derivative is $C\lambda^2$ times the Poisson mean of the
second difference of $d$, hence is bounded in magnitude by
$4BC\lambda^2$. Averaging the two adjacent pairs has the same mean by
stationarity. A return with counts $k,l$ needs a central proposal in
each independent leg, so its conditional mean has magnitude at most
$Bkl/9^2$. Shifting both indices in the same way gives $C^2$ times a
Poisson average at mean $2\lambda h$ of bounded coefficients: conditional
on the sum of the two shifted Poisson indices, their split is binomial
with success probability $1/2$, independently of $h$. The resulting
second-derivative bound is $4BC^2(2\lambda)^2$. For a twice differentiable $A$ the error
of $2A(h)-A(2h)$ relative to $A(0)$ is bounded by
$h^2\sup_{[0,2h]}|A''|$. The resulting uniform remainder bounds at
$h=.02$ are $3.4992B$ for traffic and $41.9904B$ for returns before
division by context mass. These are sufficient envelopes, not measured
biases. Moreover the small fitted bank does not inherit \eqref{eq:good}.
One draw per model cannot estimate coverage. Neither the tolerance-sized
realized errors nor a zero estimate on a reversible control demonstrates
certified estimation or a false-positive guarantee.

\section{What finite-lag returns alone can certify}
A second analysis of the same records provides a genuine, but narrower,
finite-cadence statement. It applies to the two distinct neighbors of a
range-one center on a ring and was not the prespecified endpoint. Write
$m=\Prb(g)$ for the neighbor-context mass at a stationary frame,
$p=a_g b_g$ and $q_h$ for the unconditional three-site return probability
in that context, summing over both possible starting bits.

\begin{proposition}[An excursion envelope]\label{prop:cert}
Let $\phi(t)=(1-e^{-t})/t$, $z=Ch$,
$u=h^2\phi((a_g+b_g)h)^2$ and
$\eta=(1-e^{-z})^2[1-(e^{-z}(1+z))^4]$. Then
\begin{equation}\label{eq:excursion}
 m e^{-4z}pu\ \le\ q_h\ \le\ m(pu+\eta).
\end{equation}
\end{proposition}
\begin{proof}
Condition on the initial context. Freeze both neighbors in a comparison
process while using the same central rate-$C$ proposal clock and marks.
In this two-state chain the off-diagonal transition entries are
$a_g h\phi((a_g+b_g)h)$ and $b_g h\phi((a_g+b_g)h)$. Their product
is the chance of switching on both legs, independent of the starting
central bit. With no neighbor proposals in the two legs, an event of
probability $e^{-4z}$ independent of the comparison center, the two
central paths coincide. This proves the lower bound. If a true return
occurs with no accepted neighbor flip, it implies the comparison center
also switched on both legs. Otherwise some neighbor flipped and returned
within one leg, since both neighbors agree at all three observed frames.
At least one of the four independent neighbor-by-leg clock counts is
then at least two. Both central leg counts are positive as well. The
probability of this proposal event is $\eta$. These estimates condition
on initial spins only and remain valid under state-dependent thinning.
Multiply by $m$ to finish.
\end{proof}

For each model put two-sided exact binomial intervals on the eight
$q_h$ (four contexts and two lags) and four $m$. Allocate failure
probability $0.05/12$ to each interval, using Clopper--Pearson inversion \cite{CP}.
The eight counts use 500,000 independent held-out clips each, and each
$m$ uses a million pooled stationary midpoints. Stationarity identifies
the midpoint context distribution with the initial one. The union bound
does not require different observables on one clip to be independent.
Write their simultaneous intervals as $[L,U]$ and $[m_L,m_U]$.
Decreasing $\phi$ and \eqref{eq:excursion} give per lag
\[
 \max\!\left(c^2,\frac{L/m_U-\eta}{h^2\phi(2ch)^2}\right)
 \le p \le
 \min\!\left(C^2,\frac{U}{m_L e^{-4Ch} h^2\phi(2Ch)^2}\right).
\]
Use the prior bound when a denominator vanishes. If the lower numerator
is negative only $c^2$ matters. Intersecting the two lags gives
Figure~\ref{fig:products}. The fixed construction covers the four true
products simultaneously with probability at least 95 percent per model. The coverage claim concerns this fixed
construction, not selection among post hoc rules. Beta quantiles for the
plot were evaluated in floating point.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/03-product-intervals.pdf}
\caption{What finite-lag returns certify: simultaneous intervals for
$p_g=a_g b_g$, \emph{not} for entropy production. The two counts in each
row come from 500,000 held-out clips at each lag; $g$ is the left bit
plus twice the right bit. Each bar intersects the two lag bounds, with
endpoints rounded outwards in the printed column. Diamonds are generating
products used only for validation. Coverage is at least 95 percent for the
four products jointly \emph{within} each model, not across both models.}\label{fig:products}
\end{figure}

A separate generator built by rotating bit labels, stationary iteration
of its uniformized kernel, and Poisson-series evaluation of each semigroup
agreed with the reference static, traffic and return moments to within
$7\times10^{-14}$. Direct signed contraction checked the readout of
each fitted limiting witness, with maximal discrepancy below
$2.3\times10^{-16}$ in the driven case and below $2.0\times10^{-8}$
on the reversible control. The latter involves square roots at zero.
Fixed-seed observation replay reproduced all nontiming outputs. These
are numerical consistency checks, not certified matrix enclosures.

The true driven products are $.464,.361,3.9,.0704$ and the four control
products are $.36$. All eight lie inside the corresponding intervals.
But even \emph{exact} knowledge of the four driven products cannot
certify $e$. For each context interpolate the log ratio while keeping
the product fixed:
\[
 a_g(t)=\sqrt{p_g}\exp(t A_g/2),\qquad
 b_g(t)=\sqrt{p_g}\exp(-t A_g/2),\qquad 0\le t\le1 .
\]
Here $A_g$ is the driven log rate ratio. Each log rate stays between its
two endpoint values, hence inside the prior log bracket. At $t=0$ the
uniform law balances every edge. At $t=1$ a neighboring square with
both exterior bits zero has log affinity $A_1-A_2=\log(75/13)\ne0$
(contexts numbered as in Figure~\ref{fig:products}). Detailed balance
would make the four stationary odds telescope around that square.
Thus the driven endpoint has strictly positive $e$ by \eqref{eq:ep},
independently of floating-point evaluation. The normalized stationary system is nonsingular, so its solution and $e$
vary continuously with the rates. This fixed-product path thus attains every
value from zero to the driven production (numerically $0.505817596$).
The obstruction is to using products alone. The camera also measures
traffic and static frequencies; the test neither certifies a global
inversion of those data nor rules out another estimator.

The model assumptions determine how to interpret these results. An
unknown range, heterogeneous sites with no shared table, multiple-spin
updates, vanishing backward rates or time-odd variables change the
inverse problem. Identical aggregate spin rates can arise from distinct
reservoir channels with different heat currents. Even with all the stated
assumptions the finite-data theorem does not pay for equilibration,
sensor errors or computer time. Its conclusion is about the information
in stationary model records, not physical calorimetry.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 Ultra and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\begingroup\fontsize{9.5}{11}\selectfont

\endgroup
\end{document}